\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage{tikz}
\definecolor{teal}{HTML}{08766F}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{174D71}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={How high a polynomial degree is needed to beat linear estimation?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\loss}{\mathcal L}
\newcommand{\risk}{\mathcal R}
\newcommand{\Vlin}{V_{\mathrm{lin}}}
\newcommand{\Vall}{V_{\mathrm{all}}}
\newcommand{\Ve}{\mathcal V}
\newcommand{\ii}{\mathrm i}

\newcommand{\ceil}[1]{\lceil #1\rceil}

\allowdisplaybreaks[1]
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\title{\vspace{-2.6em}How high a polynomial degree is needed\\to beat linear estimation?}
\author{Ryan Saklad}
\date{December 2026\vspace{-.6em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
A fair coin reveals either $x$ or $y$. Estimate $x+y+bz$ when
$x^2+y^2+z^2\le 2$. For the ordinary total, the unique minimax
rule through degree six multiplies the observation by $3/2$.
A degree-seven rule has strictly smaller worst-case squared error.
As $b$ varies, every odd degree from five onward occurs
as the first improving degree. We determine this degree exactly,
including the exceptional weights at which linear estimation is
minimax among \emph{all} rules. The classification follows from the
signs of finite Toeplitz determinants for the first variation on
a circle. If the first improving degree is $d$, the gain in risk
available even to unrestricted rules is at most $32\pi/(d-3)^3$.
\end{abstract}

\section{A single observation}

Suppose $(x,y,z)\in\B=\{(x,y,z)\in\R^3:x^2+y^2+z^2\le 2\}$.
We observe the identity and value of one of $x,y$, chosen uniformly.
To estimate the total, should we just multiply the observation by a
constant? A reading of large magnitude leaves little room for the other two numbers.
A nonlinear rule can exploit this constraint, yet even a quintic
cannot beat the best linear rule. How many powers does it take?

Keep this experiment fixed and vary only the coefficient of the
hidden number. Write $S_b=x+y+bz$. A rule $Q=(Q_0,Q_1)$ consists
of two functions $\R\to\R$. Its loss and risk are
\[
  \loss_b(Q;x,y,z)
    =\frac{(Q_0(x)-S_b)^2+(Q_1(y)-S_b)^2}{2},
  \qquad
  \risk_b(Q)=\sup_{\B}\loss_b(Q;x,y,z).
\]
Nature fixes the population before the draw. The functions may
differ, and no unbiasedness or regularity assumption is imposed.
A polynomial rule has degree at most $d$ if both functions do,
including arbitrary constant and even terms. Let $\Vlin(b)$ denote the
minimum risk over linear rules $(v\mapsto a_0v,v\mapsto a_1v)$,
and $\Vall(b)$ the infimum over all rules. Write $d_*(b)$ for the
least polynomial degree attaining risk strictly below $\Vlin$,
or $\infty$ if none does. We suppress $b$ in risk values when fixed.

\begin{theorem}[Classification]\label{thm:classification}
For $b=0$ and for $b^2\ge2$, linear estimation is minimax among all
rules. The respective optimal multipliers are $1$ and $2$, and the
risks are $1$ and $2b^2$.

For $0<b^2<2$ set
\begin{equation}\label{eq:parameters}
 c=\frac{b^2}{2},\qquad \delta=\arctan c,\qquad T=\frac{\pi}{4\delta}=h+r,
\end{equation}
where $h$ is a positive odd integer and $0\le r<2$. The best linear
rule uses $v\mapsto (1+c)v$ on both draws and $\Vlin=(1+c)^2$.

If $r=0$ or $r$ is the reciprocal of a positive integer, then
$\Vall=\Vlin$ and $d_*(b)=\infty$.
Otherwise, for $m=\ceil{1/r}$,
\[
                         d_*(b)=2mh+3 .
\]
Through degree $2mh+2$ the linear rule is the unique minimizer
even on the sphere. At degree $2mh+3$ one common polynomial
strictly reduces the worst-case risk on the whole ball.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.3cm,y=.43cm,font=\small]
  \draw[->,gray] (0,-.15) -- (0,7.25) node[above,black] {$d_*$};
  \draw[->,gray] (0,0) -- (2.11,0) node[right,black] {$T$};
  \foreach \x/\lbl in {0/1,.25/{\tfrac54},.333333/{\tfrac43},.5/{\tfrac32},1/2,2/3}
    \draw[gray] (\x,.12) -- (\x,-.12) node[below=2pt,black] {$\lbl$};
  \foreach \a/\b/\y/\degree in {1/2/1/5,.5/1/2/7,.333333/.5/3/9,
      .25/.333333/4/11,.2/.25/5/13,.166667/.2/6/15}{
    \draw[gray!55,densely dotted] (0,\y) node[left,black] {$\degree$} -- (\a,\y);
    \draw[link,line width=1.15pt] (\a,\y) -- (\b,\y);
    \foreach \x in {\a,\b} \draw[link,fill=white,line width=.8pt] (\x,\y) circle (1.7pt);
  }
  \draw[link,densely dotted,line width=1pt] (.159,6.35) -- (.134,7.18);
  \draw[teal,fill=teal] (.693955,2) circle (2pt);
  \draw[teal] (.693955,2.24) -- (.693955,3.5)
     node[above,teal] {ordinary total $(b=1)$};
  \node[anchor=west,align=left,font=\small] at (1.13,5.25)
    {At each omitted endpoint\\linear estimation is minimax.};
\end{tikzpicture}
\caption{The first improving degree for $1<T<3$. The open intervals
accumulate at $1$. Every odd degree from five onward occurs in
this single range.}\label{fig:degree}
\end{figure}

\begin{corollary}\label{cor:odd}
Every odd integer at least five is the first improving degree on
an open interval of positive hidden coefficients. No other finite
degree occurs.
\end{corollary}
\begin{proof}
Take $h=1$. For each $m\ge1$ use
$r=(2m+1)/(2m^2)$. Then $0<r<2$ and
$(m-1)r<1<mr$. These inequalities persist on an open interval,
and $b=\sqrt{2\tan(\pi/(4T))}$ is continuous and strictly decreasing
in $T>1$.
\end{proof}

For the ordinary total, $\tan(\pi/8)<1/2<\tan(\pi/6)$, so
$3/2<T<2$. The theorem gives $h=1$, $m=2$ and $d_*(1)=7$.
Dividing answers by three gives exactly the same degree threshold
for the mean, with linear risk $1/4$. Section~\ref{sec:seven}
gives a rational certificate independent of the classification.

The degree counts powers needed for \emph{any} strict gain. There is
a quantitative limitation on the gain itself.

\begin{theorem}[Size of the gain]\label{thm:gap}
In the finite case of Theorem~\ref{thm:classification}, write
$d=d_*(b)$. Then
\[
  0<\Vlin-\Vall
   \le \frac{4\pi}{m^4 h^3}
   \le \frac{32\pi}{(d-3)^3}.
\]
\end{theorem}

For example, the degrees along $1<T<3$ become unbounded as $T$
approaches $1$ outside the exceptional set, but there the gain is
at most of order $d^{-4}$. The same phenomenon occurs strictly
inside the parameter range, near every odd $h\ge3$ approached
from above. We make no claim that the powers in these upper
bounds are sharp.

\subsection{Related problems}

Chen, Valiant and Valiant~\cite[Fact~1 and Appendix~D, Example~4]{cvv}
study a random sample set and a target set. Their \emph{semilinear}
rules choose coefficients as a function of the draw. They already
show that allowing more general answers can lower the risk on a
box. Brown-Cohen~\cite[Theorem~2.4]{brown} also considers the
semilinear benchmark on a Euclidean ball. The broader question of how
much one can gain by leaving the linear class also arose in an
archived run of CausalSmith, the framework of Tan and Syrgkanis~\cite{csm}.
The run studies assignment designs and linear estimators for
off-policy estimation~\cite{run}.
Whereas universal risk comparisons vary the sampling scheme or
design size, here the design and dimension stay fixed
while the target changes.

Minimax sampling theory includes affine rules for simple random
sampling from a bounded interval~\cite{aggarwal,hodges,lehmann}
and formulations as a linear game~\cite{stenger}. In experimental
design, nonlinear rules under independent treatment assignment
provide related comparisons~\cite{hull,sud}. In the Gaussian
sequence model, linear estimation of the entire signal under
squared error is asymptotically minimax on ellipsoids satisfying
Pinsker's hypotheses~\cite{pinsker} and within a universal factor of
minimax on hyperrectangles~\cite{dlm}. For a continuous scalar linear functional
in Gaussian white noise, a universal factor holds on closed symmetric
convex classes~\cite[Theorem~3]{ih}. Bounded normal means exhibit
discrete least-favorable priors and nonlinear minimax rules~\cite{cs,bickel}.
Here the randomness comes from revealing a single noiseless coordinate,
and a joint bound on the three squared magnitudes is essential.

Degree restrictions also occur in multistage robust optimization
\cite{bip} and in the study of estimation by
low-degree polynomials~\cite[Fact~1.1]{sw}. In the latter setting
one can measure performance against a fixed joint law by projection
onto polynomial tests. Our lower bound constructs a law on a circle
of maximizers for the linear rule. Its moments rule out improvements up to the threshold. A negative
Toeplitz determinant or a pole in the moment recurrence then gives
an improving polynomial. At the exceptional parameters a separate argument
excludes \emph{every} possible improvement. Section~\ref{sec:gain}
compares this fixed-radius question to linear quadratic team
problems with a bound at every radius.

\section{The maximizing circle}\label{sec:circle}

We may take $b\ge0$ by reflecting the hidden coordinate. First,
if $b=0$, outputting the observation costs at most one, with a
matching lower bound from $z=0$ and independent uniform signs
$x,y$. If $b^2\ge2$, outputting twice the observation has loss
\[
                  (x-y)^2+b^2z^2\le 2b^2.
\]
The two points $(0,0,\pm\sqrt2)$ give the reverse bound after
averaging, even for arbitrary rules.

Henceforth $0<b^2<2$. With $c,\delta,T$ as in
\eqref{eq:parameters}, define
\[
  \phi=\frac{\pi}{4}-\delta,\qquad
  a=\tan\phi=\frac{1-c}{1+c},\qquad
  p=\frac b{1+c},\qquad a^2+2p^2=1.
\]
The reference pair $Q^\circ$ outputs $(1+c)v$ on observing $v$.
Set $u=(x+y)/2$, $s=(x-y)/2$ and $t=au+pz$.

\begin{lemma}\label{lem:circle}
The risk of $Q^\circ$ is $(1+c)^2$. Its maximizers form the circle
\begin{equation}\label{eq:circle}
 \begin{aligned}
  s&=\cos\theta,\qquad t=\sin\theta,\qquad z=2pt,\\
  x&=s+at=\frac{\cos(\theta-\phi)}{\cos\phi},
  \qquad
  y=-s+at=-\frac{\cos(\theta+\phi)}{\cos\phi}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The residuals are $(1+c)(s-t)$ and $(1+c)(-s-t)$, giving loss
$(1+c)^2(s^2+t^2)$. The identity
\[
 x^2+y^2+z^2
    =2(s^2+t^2)+2(u-at)^2+(z-2pt)^2
\]
implies $s^2+t^2\le1$ with equality exactly in~\eqref{eq:circle}.
\end{proof}

For a common correction $f$ define the first variation, up to
a positive factor, by
\[
 (\Ve f)(\theta)=\tfrac12\big\{(s-t)f(x)+(-s-t)f(y)\big\},
 \qquad (x,y,z)\ \text{as in \eqref{eq:circle}}.
\]

\begin{lemma}[Testing for improvement]\label{lem:variation}
Suppose a pair $Q$ has loss at most $(1+c)^2$ on the circle.
Write $D_i(v)=Q_i(v)-(1+c)v$ and let
\[
 f(v)=\tfrac14\big[D_0(v)-D_0(-v)+D_1(v)-D_1(-v)\big].
\]
Then $\Ve f\le0$ everywhere. If $(\Ve f)(\theta)=0$,
both $D_i$ vanish at $x(\theta)$ and $-x(\theta)$.
If the loss is strictly smaller everywhere, then $\Ve f<0$
everywhere. Conversely, if $f$ is continuous and $\Ve f<0$
everywhere, adding $\varepsilon f$ to both reference answers
strictly reduces the risk for all sufficiently small $\varepsilon>0$.
\end{lemma}

\begin{proof}
On the circle the change in loss from using $Q$ is
\[
 (1+c)\{(s-t)D_0(x)+(-s-t)D_1(y)\}
       +\tfrac12\{D_0(x)^2+D_1(y)^2\}.
\]
Average over the four populations obtained by exchanging the
first two coordinates and negating all coordinates. The first
term averages to $2(1+c)\Ve f$. The second is nonnegative and
forces the stated equalities.

For the converse, the change at any population after adding
$\varepsilon f$ is $\varepsilon G+\varepsilon^2 H$ with continuous
$G,H$ on $\B$ and $G=2(1+c)\Ve f$ on the circle. By compactness,
$G$ is bounded above by a strictly negative constant in an open
neighborhood of the circle. On its compact complement the initial
loss has uniform slack below $(1+c)^2$. A common small step works
on both sets.
\end{proof}

\section{When no rule can do better}

The two observations in~\eqref{eq:circle} involve arguments separated
by $2\phi$. Following that rotation gives a direct proof for the
exceptional parameters. For the remaining parameters the same signs
will enter a determinant.

\begin{lemma}[Exceptional angles]\label{lem:angle-exception}
Let $0<\delta<\pi/4$ and $\phi=\pi/4-\delta$.
The reference is minimax against arbitrary pairs of answers in either case below.
\begin{enumerate}
\item\label{case:angle-path}
For some integer $j\ge1$, $\cos(2j\phi)=0$ and
$\cos(2k\phi)\sin(2(k+1)\phi)>0$ for $0\le k<j$.
\item\label{case:angle-cycle}
$\delta=\pi/(4j)$ for an odd integer $j\ge3$.
\end{enumerate}
In each case every competitor has loss at least $(1+\tan\delta)^2$
at a point of the active circle.
\end{lemma}

\begin{proof}
If a competitor had strictly smaller loss everywhere on that circle,
the first variation on the active circle would be strictly negative
everywhere. Averaging over the two draws and the two signs preserves
this inequality and gives a common odd correction $f$. No smoothness
of either answer is needed, since the loss is quadratic in the answers.

For a starting angle $u$ let
\[
 u_k=u+2k\phi,\qquad \theta_k=\pi/4+u_k,\qquad
 t_k=\frac{\cos(\theta_k-\phi)}{\cos\phi}.
\]
The two observations at $\theta_k$ are $t_k$ and $-t_{k+1}$.
Since $f$ is odd, the strict inequality for the variation reads
\begin{equation}\label{eq:angle-transport}
 \cos(u_k) f(t_{k+1}) < \sin(u_k) f(t_k) =: A_k .
\end{equation}
In case~\ref{case:angle-path} take $u=0$. We start with $A_0=0$.
Since $\cos(u_k)$ and $\sin(u_{k+1})$ have the same nonzero sign
for $k<j$, \eqref{eq:angle-transport} gives $A_k<0$ for $1\le k\le j$
by induction. At $k=j$ it gives $0<A_j$.

In case~\ref{case:angle-cycle} take $u=\delta$ and write $j=2n+1$.
Then $\phi=2n\delta$ and $2j\phi=n\pi$. The angles
$u_{k+1}$ and $u_{k+1}+2\delta$ have the form
$(4r+1)\delta$ and $(4r+3)\delta$, where $r=n(k+1)$.
They lie strictly between the same consecutive multiples of
$\pi=4j\delta$. Thus
\[
 r_k=\frac{\cos u_k}{\sin u_{k+1}}
     =\frac{\sin(u_{k+1}+2\delta)}{\sin u_{k+1}}>0 .
\]
We have $A_j=A_0$ by oddness and $r_0=1$. The identity
$\sin(u_{j-k+1})=(-1)^n\cos(u_k)$ gives $r_k r_{j-k}=1$.
Equation~\eqref{eq:angle-transport} gives $r_k A_{k+1}<A_k$,
so $A_1<A_j$. If $A_k<A_{j-k+1}$ for $1\le k<j$, then
\[
 r_k A_{k+1}< A_k < A_{j-k+1} < r_k A_{j-k} .
\]
Consequently $A_{k+1}<A_{j-k}$. Induction reaches $A_j<A_1$,
a contradiction.
\end{proof}

\begin{lemma}[Where the pivot changes sign]\label{lem:angle-arithmetic}
Let $0<\delta<\pi/4$, $\phi=\pi/4-\delta$,
$T=\pi/(4\delta)$ and
$\sigma_k=\cos(2k\phi)\sin(2(k+1)\phi)$ for $k\ge0$.
Write $T=h+r$, with $h$ a positive odd integer and $0\le r<2$.
If $r>0$, put $m=\lceil 1/r\rceil$ and $j=mh+1$.
Then $\sigma_k>0$ for $0\le k<j$.
At $k=j$ we have $\cos(2j\phi)=0$ if $mr=1$, and
$\sigma_j<0$ if $mr>1$.
\end{lemma}

\begin{proof}
Take $h=2\lfloor(T-1)/2\rfloor+1$. For $r>0$,
$(m-1)r<1\le mr<2$, where the last inequality follows from
$r<2$ if $m=1$ and from $r<1$ otherwise.
For $k\le mh$ write $k=qh+d$ with $0\le d<h$, and put $x=d-qr$.
Since $2T\delta=\pi/2$ and $h$ is odd,
\[
 2k\phi=q\frac{h-1}{2}\pi+\frac{d\pi}{2}-2x\delta .
\]
Consequently
\[
 \sigma_k=\begin{cases}
 \cos(2x\delta)\cos(2(x+1)\delta), & d\text{ even},\\
 \sin(2x\delta)\sin(2(x+1)\delta), & d\text{ odd}.
 \end{cases}
\]
In the even case $-T<x$ since $qr\le mr<1+r\le T$,
and $x+1\le h<T$. Both cosines are positive.
In the odd case $d\ge1$ implies $q<m$, so
$0<x<x+1\le h<T$ and both sines are positive.

At $k=mh+1$ take $q=m$ and $d=1$ in the same identity, also
when $h=1$. Now $x=1-mr\in(-1,0]$.
For $x=0$ the first cosine factor $\cos(2k\phi)$ vanishes.
For $x<0$ the two sines have opposite signs.
\end{proof}

Thus the unrestricted optimality conclusion of
Lemma~\ref{lem:angle-exception} holds whenever
$T$ is an odd integer or $T=h+1/m$ for a positive odd integer
$h$ and a positive integer $m$.

\section{Which degree first improves the risk?}

Let $e_k(\theta)=\cos(2k\theta)$ and $\alpha_k=2k\phi-\delta$.
Using the Chebyshev polynomials $T_n(\cos u)=\cos(nu)$
\cite[(18.5.1)]{dlmf}, set $q_n(v)=T_n(v\cos\phi)$.
For odd $n$, substitution in~\eqref{eq:circle} gives
\[
 \Ve q_n=\tfrac12(\cos(n\phi)+\sin(n\phi))\cos((n+1)\theta)
       +\tfrac12(\cos(n\phi)-\sin(n\phi))\cos((n-1)\theta).
\]
In particular
\begin{equation}\label{eq:waves}
           \sqrt2\,\Ve q_{2k+1}
                 =\cos\alpha_k\, e_{k+1}-\sin\alpha_k\,e_k .
\end{equation}

The odd polynomials $q_1,q_3,\ldots,q_{2n-1}$ span all odd
polynomials through degree $2n$. For a probability law annihilating
their variations, the cosine moments $C_k=\E e_k$ must satisfy
\begin{equation}\label{eq:moments}
 C_0=1,\qquad \cos\alpha_k\,C_{k+1}=\sin\alpha_k\,C_k
                  \qquad(0\le k<n).
\end{equation}
We will use both directions of this observation. A solution by a
positive law rules out improvement. A negative quadratic form for
these moments supplies the improving polynomial explicitly.

\subsection{Positive moments}

\begin{lemma}[Finite cosine quadrature]\label{lem:toeplitz}
Let $n\geq 0$, $c_0,\ldots,c_n\in\mathbb R$ and
$M(c)=(c_{|i-j|})_{0\leq i,j\leq n}$.
If $M(c)$ is positive semidefinite, there are nonnegative weights
$w_j$ and angles $\theta_j\in[0,\pi/2]$, $0\leq j\leq n$, with
\[
   \sum_{j=0}^{n} w_j\cos(2k\theta_j)=c_k,\qquad 0\leq k\leq n .
\]
If $M(c)$ is positive definite, then for each prescribed $t\in\mathbb R$
there is a positive finite quadrature with the same moments charging $t$.
Consequently its value on $f\leq 0$ is strictly negative if $f(t)<0$.
\end{lemma}
\begin{proof}
This is the real cosine consequence of classical trigonometric moment
representation \cite{caratheodory1911,caratheodoryfejer1911,yangxie}.
We give a real proof following the equal-Gram shift argument
\cite{gurvitsbarnum,chaovandenberghe,yangxie}.
Choose $v_0,\ldots,v_n$ in $\mathbb R^{n+1}$ with Gram matrix $M(c)$.
There is an orthogonal $U$ taking $v_i$ to $v_{i+1}$ for $i<n$, since
these two lists have the same Gram matrix. Indeed, after matching the
first $i$ vectors, the current image and the target of the next have
equal norm. Their difference is orthogonal to every matched vector.
If the difference is nonzero, reflection in its perpendicular hyperplane
matches the new vector while fixing the previous ones.

Take an orthonormal eigenbasis $e_j$ of $U+U^{-1}$.
The eigenvalues have absolute value at most two, so write them as
$2\cos(2\theta_j)$ with $0\leq\theta_j\leq\pi/2$.
The cosine recurrence, starting at $k=0,1$, gives
$(U^k+U^{-k})e_j=2\cos(2k\theta_j)e_j$.
Pairing the symmetrized powers against $v_0$ on both sides now
gives the formula with $w_j=\langle e_j,v_0\rangle^2$.

For positive definite $M(c)$ write $d_k=\cos(2kt)$. Subtract
$\varepsilon d$ for a sufficiently small $\varepsilon>0$. Indeed
$\min_{\|x\|=1} x^\top M(c)x/(1+|x^\top M(d)x|)>0$, and taking this
minimum as $\varepsilon$ preserves positive definiteness. Apply the first
part and restore the mass $\varepsilon$ at $t$. Compare the rank-one
complex subtraction in \cite[proof of Theorem~1]{yangxie}.
\end{proof}

\begin{lemma}[The moment determinant]\label{lem:det}
Suppose $\cos\alpha_k\ne0$ for $0\le k<n$ and define the $C_k$ by
\eqref{eq:moments}. Then
\begin{equation}\label{eq:det}
 \det (C_{|i-j|})_{0\le i,j\le n}=
 \prod_{k=0}^{n-1}\left(\frac{\sigma_k}{\cos^2\alpha_k}\right)^{n-k},
 \qquad \sigma_k=\cos(2k\phi)\sin(2(k+1)\phi).
\end{equation}
In particular, if $\sigma_k>0$ for $k<n$, all required denominators
are nonzero and the matrix is positive definite.
\end{lemma}

\paragraph{Origin of the formula.}
The determinant is a specialization of known formulas.
Write $A=e^{-2\ii\delta}$, $q=e^{4\ii\phi}=-A^2$ and
$(a;q)_j=\prod_{\ell=0}^{j-1}(1-aq^\ell)$. Then
\[
 \tan\alpha_k=\ii\,\frac{1-Aq^k}{1+Aq^k},\qquad
 C_j=\ii^j\,\frac{(A;q)_j}{(-A;q)_j}.
\]
These are Pastro moments~\cite{pastro,vinetz,zed}.
Take $\mu=\ii$, $\nu=-\ii$, $\beta=-1/A$ in
Vinet and Zhedanov~\cite[(3.20)]{vinetz}, so their moments
$c_j$ and $c_{-j}$ both equal $C_j$ by $q=-A^2$.
For regular parameters their equations (1.4)--(1.5) give determinant
$\prod_{j=0}^n h_j$ by replacing monomials in the rows by the
monic polynomials. Their (3.16)--(3.17) give
\[
 \frac{h_{k+1}}{h_k}=\frac{b_{k+1}}{d_{k+1}}
  =\frac{(1-q^{k+1})(1+q^k)}{(1+Aq^k)^2}
  =\frac{\sigma_k}{\cos^2\alpha_k},
\]
yielding~\eqref{eq:det}. See also~\cite[(2.5)]{zed} and, for related
finite orthogonality at roots of unity,~\cite{szultra,szaw}.
We give a direct real proof valid even with vanishing numerators.
Its product determinant specializes Krattenthaler~\cite[Lemma~3, (2.8)]{kratt}
since after extracting exponentials all factors are linear in a common row variable.

\begin{proof}[Proof of Lemma~\ref{lem:det}]
Put $\rho=2\phi$. For rows and columns $0\le i,j\le n$ form
\[
 P_n(u,v)_{ij}=(-1)^i
   \prod_{\ell=0}^{j-1}\sin((\ell-i)\rho+u)
   \prod_{\ell=j}^{n-1}\cos((\ell-i)\rho+v).
\]
Set $g_j=\prod_{k<j}\cos\alpha_k$. Then
$P_n(-\delta,-\delta)_{ij}=g_i g_{n-i} C_{|i-j|}$.
Indeed at $j=i$ the sine factors are $-\cos\alpha_{i-\ell-1}$, and
each step away from the diagonal multiplies the entry by
$\tan\alpha_{|i-j|}$ using the old column $j$.
The product of the row factors is $(\prod_{j=0}^n g_j)^2$.

For general $u$ and fixed $v=-\delta$, take $j=n-1,\ldots,0$ in that
order and replace column $j+1$ by
$\cos(j\rho+v)\,\mathrm{col}_{j+1}-\sin(j\rho+u)\,\mathrm{col}_j$.
This multiplies the determinant by $g_n$ and replaces the factor
at $\ell=j$ by $-\sin(i\rho)\cos(u-v)$. Expanding along the first
row, whose only nonzero entry is $g_n$, and canceling gives
\[
 \det P_n(u,v)=\cos^n(u-v)\Big(\prod_{i=1}^n\sin(i\rho)\Big)
                             \det P_{n-1}(u-\rho,v).
\]
Indeed, decreasing the row index absorbs the minus sign, and
decreasing the column index shifts the sine arguments by $-\rho$.
Iteration starting at $u=v$ gives
$\prod_{k<n}\sigma_k^{n-k}$. Dividing by the row multipliers
proves~\eqref{eq:det}. Finally
\begin{equation}\label{eq:pivot}
 \sigma_k=\cos(\alpha_k+\delta)\cos(\alpha_k-\delta)
          =\cos^2\alpha_k-\sin^2\delta.
\end{equation}
Thus positivity of the $\sigma_k$ gives nonzero denominators and
positive leading principal minors, as required.
\end{proof}

\subsection{The two sides of the threshold}

\begin{proposition}\label{prop:strict}
If $\sigma_k>0$ for $0\le k<n$ and $n\ge1$, the reference pair is
the unique minimizer through degree $2n$. If in addition
$\sigma_n<0$, a common polynomial of degree at most $2n+1$
strictly improves the risk.
\end{proposition}

\begin{proof}
Suppose two polynomials through degree $2n$ have loss at most
$(1+c)^2$ on the sphere. For their odd correction $f$ in
Lemma~\ref{lem:variation}, $\Ve f\le0$. By Lemmas~\ref{lem:toeplitz}
and~\ref{lem:det} the moments through order $n$ have a positive
quadrature charging any one prescribed angle. Under each such rule
$\Ve f$ has average zero by~\eqref{eq:waves}--\eqref{eq:moments},
so it vanishes everywhere. Both answers agree with the reference
on the interval swept out by $x(\theta)$, hence identically.

For the strict gain write
$F_k=e_k-C_k$. Equation~\eqref{eq:waves} implies that
for $k\ge 1$, $F_k$ is the variation of an odd polynomial of degree at most
$2k-1$ whenever the moment recurrence has no pole through $C_k$.
Indeed $F_0=0$ and
\[
              \cos\alpha_k\,F_{k+1}
               =\sqrt2\,\Ve q_{2k+1}+\sin\alpha_k\,F_k .
\]

Suppose first that $\cos\alpha_n\ne0$. Define $C_{n+1}$ by
the next step of~\eqref{eq:moments}. Lemma~\ref{lem:det} gives
a strictly negative determinant at this size. Take a real vector
$w=(w_0,\ldots,w_{n+1})$ with
\mbox{$A=\sum_{i,j}w_iw_j C_{|i-j|}<0$}.
The function
\[
 -\sum_{i,j} w_iw_j F_{|i-j|}(\theta)
     = A-\left|\sum_{j=0}^{n+1}w_j e^{2\ii j\theta}\right|^2
\]
is strictly negative everywhere. The left side is the variation
of a common polynomial through degree $2n+1$.

If $\cos\alpha_n=0$, the last wave gives a nonzero multiple of
$e_n$. Moreover $C_n\ne0$. Otherwise $\sin\alpha_j=0$ for some
$j<n$. Since $\alpha_0=-\delta$ we have $j>0$, giving
$\cos(2(n-j)\phi)=\cos(\alpha_n-\alpha_j)=0$ in contradiction
to $\sigma_{n-j}>0$. We can therefore combine $e_n$ and $F_n$
to realize the constant $-1$ as a variation. In both cases
Lemma~\ref{lem:variation} converts the variation into a strict gain.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:classification}]
Lemmas~\ref{lem:angle-exception} and~\ref{lem:angle-arithmetic}
settle the exceptional cases. Otherwise Lemma~\ref{lem:angle-arithmetic}
gives the hypotheses of Proposition~\ref{prop:strict} at $n=mh+1$.
\end{proof}

\section{How much can the extra degree buy?}

\begin{lemma}[A lower bound from each exceptional weight]\label{lem:near}
Suppose $0<b_0<\sqrt2$ is exceptional in Theorem~\ref{thm:classification}.
For every $b\ge0$,
\[
         \Vall(b)\ \ge\
         \left(1+\frac{b^2}2-\frac{(b-b_0)^2}2\right)^2 .
\]
\end{lemma}
\begin{proof}
On the reference circle for $b_0$ write $c_0=b_0^2/2$.
The totals there are proportional,
\[
 S_{b_0}=2t,\qquad
 S_b=\frac{1-c_0+bb_0}{1+c_0}\, S_{b_0}.
\]
The multiplier is positive. Divide both answers of any rule
by this multiplier and apply Lemma~\ref{lem:angle-exception},
whose proof supplies a witness on that very circle.
Scaling back gives the bound $(1-c_0+bb_0)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Take $b\ge0$ and write $X=h+1/m$, $Y=h+r$,
$\beta(Y)=\sqrt{2\tan(\pi/(4Y))}$. Then $b=\beta(Y)$ and
$b_0=\beta(X)$ is exceptional. We have $1<X<Y$ and
\[
             m^2(Y-X)=m(mr-1)<mr<2,
\]
using $(m-1)r<1$ and $mr<2$ from Lemma~\ref{lem:angle-arithmetic}.
Set $\eta=\pi/(4X)$ and $\delta=\pi/(4Y)$. On $[0,\pi/4]$
the derivative of the tangent is between one and two. Hence
\[
 b_0^2-b^2\le 4(\eta-\delta),\qquad
 (b_0+b)^2\ge 4b^2\ge 8\delta .
\]
Dividing gives
\[
 (b_0-b)^2\le\frac{2(\eta-\delta)^2}{\delta}
      =\frac{\pi(Y-X)^2}{2X^2 Y}\le\frac{2\pi}{m^4 h^3}.
\]

By Lemma~\ref{lem:near} the gain is at most
$(1+b^2/2)(b-b_0)^2\le2(b-b_0)^2$. The claimed bounds follow
since $d-3=2mh$ and $m\ge1$.
\end{proof}

\section{Why fixing the radius matters}\label{sec:gain}

The two answers also describe a static team. One player sees $x$,
another sees $y$, and their joint cost is the average of their
squared errors. In the deterministic linear quadratic team problem,
an important criterion is the smallest $\gamma$ such that
\begin{equation}\label{eq:induced}
             \loss_b(Q;x,y,z)\le\gamma\,\frac{x^2+y^2+z^2}{2}
                      \qquad\text{for every }(x,y,z)\in\R^3 .
\end{equation}
For a linear rule, homogeneity makes this equivalent to the risk bound
on $\B$. For general rules the values can differ. In
\eqref{eq:induced} the optimal value is always the linear one,
in agreement with Gattami and Bernhardsson~\cite[Theorem~1]{gb}
and Gattami~\cite[(6.1)]{gattami12}.

Here is a direct check for $0<b^2<2$ and $b>0$.
Suppose $\gamma<(1+c)^2$ were feasible.
Scale the active circle by any $\lambda>0$. After division of
the answers by $\lambda$, Lemma~\ref{lem:variation} and its proof
give a common odd correction $f$ satisfying
\[
 (s-t) f(\lambda x)+(-s-t)f(\lambda y)
             \le -\kappa\lambda,\qquad
 \kappa=\frac{(1+c)^2-\gamma}{1+c}>0.
\]
Here $f$ is formed once from the unscaled answers. Take $t>0$ and
$s=\sqrt a\,t$ on the circle. Then $x>0>y$,
$(s-t)x+(-s-t)y=0$, and $0<\rho=|y|/x<1$.
Thus $g(v)=f(v)/v$ satisfies
\[
            g(v)\ \ge\ g(\rho v)+\frac{\kappa}{(t-s)x}
                       \qquad(v>0).
\]

Iteration contradicts boundedness of $g$,
which follows by testing~\eqref{eq:induced} on the two visible
coordinate axes. This argument uses no measurability assumption.

This distinction clarifies a possible reading of
Gattami~\cite[Section~VI, after~(16)]{gattami15}. The display for $J$
there uses the notation $x\le1$ before passing to an inequality for
all $x$ with a squared-norm factor. If the former is read as a
fixed Euclidean unit ball, that passage requires an additional
assumption. Rescaling our ball to unit radius preserves the
separation. Gattami~\cite[Theorem~4]{gattami15} treats the all-state
inequalities~(17), which are consistent with the comparison above.

\appendix
\section{An explicit certificate for the ordinary mean}\label{sec:seven}

The general proof locates the threshold by a sign test. The following
short argument gives a concrete correction with integer coefficients
for the case $b=1$.
\begin{theorem}[A Euclidean ball, and the first improving degree]\label{thm:two-ball}
Draw $x$ or $y$ with equal probabilities to estimate $x+y+z$ on
$x^2+y^2+z^2\le2$. Among all rules polynomial in the observed value
of degree at most six, allowing separate coefficients for each draw,
the minimax squared risk is $9/4$. It is attained by multiplying
the observed value by $3/2$. A single polynomial of degree seven
on both draws attains a strictly smaller worst-case risk.
For the ordinary mean, divide the risks by nine.
\end{theorem}
\begin{proof}
For the linear rule, the slack below $9/4$ is
\[
 \tfrac98(2-x^2-y^2-z^2)+\tfrac18(2x+2y-z)^2 .
\]
The maximizing circle is therefore
\[
 x=t/3+s,\qquad y=t/3-s,\qquad z=4t/3,\qquad t^2+s^2=1 .
\]
Its two residuals are $\tfrac32(s-t)$ and $\tfrac32(-s-t)$.
For an odd polynomial $f$ put
\[
 L_f(w)=\tfrac12\{(s-t) f(t/3+s)+(-s-t)f(t/3-s)\},
 \qquad w=s^2.
\]
This is a polynomial in $w$. Take $w$ with distribution
\[
   \frac{567}{1364}\,\delta_0
  +\frac{2888}{5115}\,\delta_{31/76}
  +\frac{13}{660}\,\delta_1 ,
\]
where $\delta_v$ denotes a point mass at $v$. Choose the signs
of $s,t$ independently and fairly. The first three moments of $w$
are $1/4,5/44,97/1672$. They give $\mathbb E L_f=0$ for
$f(v)=v,v^3,v^5$, since the three polynomials, in order, are
\[
 \frac{4w-1}{3},\qquad
 \frac{44w^2-16w-1}{27},\qquad
 \frac{304w^3+12w^2-72w-1}{243}.
\]
The two summands in $L_f$ have the same expectation by exchange.
Even monomials give zero by global sign symmetry. Thus on each
draw the linear residual is orthogonal to every polynomial in the
observation of degree at most six. Squaring and averaging proves
the lower bound.

For the upper bound, add $\varepsilon f(v)$ to the answer at $v$, where
\[
 f(v)=1719v-19305v^3+56862v^5-41553v^7.
\]
The coefficients are obtained by matching powers in the identity
\[
 L_f(w)=-73-8816(w^2-w/2)^2 .
\]
At each point of the maximizing circle the derivative of the loss
at $\varepsilon=0$ is $3 L_f(w)\le -219$. By continuity it stays
uniformly negative in a neighborhood of the circle for all
sufficiently small positive $\varepsilon$. On the compact
complement the original loss has uniform slack and the
change tends uniformly to zero. Thus a common positive
$\varepsilon$ gives strict improvement on the entire ball.
\end{proof}

\section{A finite grid in a resonant case}\label{sec:grid}

Take $T=2K+1/2$, $K\ge1$. Then $h=2K-1$ and $m=1$
in Theorem~\ref{thm:classification}, so the first improving degree
is $4K+1$. Formula~\eqref{eq:waves} has a vanishing leading
multiplier at $k=2K$. The upper bound can be obtained immediately
by backward elimination. For the lower bound we give explicit
quadrature nodes, avoiding matrix diagonalization. For the general
positive trigonometric quadrature problem see~\cite{peher}.
In this appendix only, $m$ denotes the grid size.
\begin{lemma}[A shifted positive quadrature]\label{lem:quadrature}
Let $K\ge1$, $m=4K+1$, $\delta=\pi/(2m)$ and $\phi=\pi/4-\delta$.
Set $C_0=1$ and determine $C_1,\ldots,C_{2K}$ by
\begin{equation}\label{eq:quadrature-recurrence}
 C_{j+1}\sin\bigl(2(j+1)\phi+\delta\bigr)
   = C_j\sin(2j\phi-\delta),\qquad 0\le j<2K .
\end{equation}
There is a probability distribution on
$\theta_i=\pi/4+i\pi/m$, $0\le i<m$, with cosine moments
$\mathbb E\cos(2j\theta)=C_j$ for $0\le j\le2K$.
Exactly one of the $m$ weights is zero, at $i=4K$.
\end{lemma}

\begin{proof}
For $j=2k$ and $j=2k+1$, respectively, the multipliers taking $C_j$
to $C_{j+1}$ are $-\tan((4k+1)\delta)$ and $\cot((4k+3)\delta)$.
The angles here are in $(0,\pi/2)$, so the recurrence is well defined
and $A=(-1)^K C_{2K}>0$. Put
\[
 P(\theta)=1+2\sum_{j=1}^{2K}C_j\cos(2j\theta),\qquad
 P_i=P(\theta_i).
\]
Use weights $P_i/m$. For $1\le l<m$, the sum of
$\cos(2l\theta_i)$ over the grid vanishes by the finite geometric
series. Products of two of the listed cosines involve frequencies
$2l$ with $l\le4K<m$. Thus the weights sum to one and their moments
are the prescribed ones. It remains to check their signs. This step
depends on the shift.

The key cancellation is
\begin{equation}\label{eq:quadrature-residual}
 \sin(x-\delta)P(\phi+x)-\sin(x+\delta)P(\phi-x)
       =-2A\cos(mx).
\end{equation}
Indeed the constant term in $P$ contributes $-2\sin\delta\cos x$.
The term at frequency $2j$ contributes
\[
 2C_j\bigl[\sin(2j\phi-\delta)\cos((2j+1)x)
 -\sin(2j\phi+\delta)\cos((2j-1)x)\bigr].
\]
Consecutive terms cancel by~\eqref{eq:quadrature-recurrence}.
Only the frequency $m$ remains, with coefficient
$2C_{2K}\sin(K\pi-m\delta)=-2A$.

Write $s_i=\sin(i\pi/m)$ and $c_i=\cos(i\pi/m)$.
Substitute $x=(2i+1)\delta$ and $x=-\pi/2-(2i+3)\delta$ in
\eqref{eq:quadrature-residual}, using evenness and the period $\pi$ of $P$.
For $0\le i\le2K-1$ this gives
\begin{align}
 s_i P_i &= s_{i+1}P_{4K-i},\label{eq:quadrature-reflect}\\
 c_{i+2}P_{i+2} &= 2A(-1)^i+c_{i+1}P_{4K-i}.\label{eq:quadrature-step}
\end{align}
The first identity gives $P_{4K}=0$. For even $i$ from $0$ to $2K-2$
the second identity gives $P_{i+2}>0$ whenever $P_{4K-i}\ge0$.
The first identity then gives the next reflected weight. This proves
positivity at $2,4,\ldots,2K$.

For $i=2K-1$ the two subscripts $i+2$ and $4K-i$ agree.
Since $c_{2K+1}=-c_{2K}<0$, the second identity gives
$P_{2K+1}=A/c_{2K}>0$. The first gives $P_{2K-1}>0$.
Now descend through the odd indices. Given $P_{i+2}>0$ for odd
$1\le i\le2K-3$, the second identity gives
$c_{i+1}P_{4K-i}=2A+c_{i+2}P_{i+2}>0$, and the first gives $P_i>0$.
Finally $x=-\pi/2-\delta$ in~\eqref{eq:quadrature-residual} gives
$P_0=2A+c_1P_1>0$. Reflection accounts for every remaining index.
\end{proof}

\begin{proposition}\label{prop:angle-unique}
For the grid parameters the reference is the unique minimizer through
degree $4K$, already under the loss bound on the sphere.
\end{proposition}
\begin{proof}
Take the probability distribution in
Lemma~\ref{lem:quadrature} and average its law on the active circle
over the four transformations generated by interchanging the first
two sites and negating the population. Let $D_i(t)$ be the difference
between the polynomial answer on draw $i$ and the reference answer
at observation $t$. Under this symmetrized law the first variation
uses the common odd part
\[
 \frac{D_0(t)-D_0(-t)+D_1(t)-D_1(-t)}4 .
\]
It vanishes in expectation by~\eqref{eq:waves} and Lemma~\ref{lem:quadrature}.
The reference attains its worst risk at every point of the support.
Thus a competitor with no greater worst risk must have
$\mathbb E[D_0(x)^2+D_1(y)^2]=0$.
For either draw the support contains both signs of
\[
 \frac{\cos((2i+1)\delta)}{\cos\phi},\qquad 0\le i<4K.
\]
Indeed these are the first coordinates of the positive-weight
nodes and their negatives. Interchange gives the same observations
on the other draw. The negative of the value for $i=0$ adds the
value for $i=4K$. The resulting $4K+1$ values are distinct by strict
decrease of cosine on $[0,\pi]$. Each polynomial $D_i$ therefore
vanishes identically.

\end{proof}

\section*{Formal verification and provenance}

Lean~4 proofs using Mathlib cover the classification for every
real $b$, the occurrence of every odd threshold from five onward
on a nonempty open interval, the quantitative gain bound, and the
explicit certificates in both appendices. The comparison in
Section~\ref{sec:gain} and the identification with the Pastro
family are given in prose. The real construction for
Lemma~\ref{lem:toeplitz} uses orthogonal reflections and a symmetric
operator. An earlier Lean development~\cite{mcbee} includes a
complex Vandermonde decomposition in one variable of positive degree.

The question grew out of the linear-versus-nonlinear estimation
problem in~\cite{cvv,csm,run}. Under the author's direction,
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon helped formulate the degree
question, derive the examples and proofs, search the literature,
formalize the arguments and write the manuscript.

\setlength{\bibsep}{0.5pt}

\end{document}